\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,upquote,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\title{The two-unit welfare constant and iterated exponential equations under Schanuel's conjecture}
\author{Christopher D. Long\\[3pt]\small\href{https://orcid.org/0009-0002-7614-381X}{ORCID 0009-0002-7614-381X}}
\date{January 2, 2027}
\begin{document}
\maketitle
\begin{abstract}
Lin et al. identified a welfare ratio $\beta$ that is sharp for a family of two-unit bilateral trade instances. Assuming Schanuel's conjecture, we prove that $\beta$ is transcendental over the field obtained by iteratively solving polynomial equations in one variable and finitely many exponentials of that variable, with coefficients and slopes from earlier steps and rationally independent slopes at each step. This excludes finite expressions using algebraic operations, exponentials, logarithms and nested Lambert $W$ functions. We give a general criterion using two exponential arguments and apply it to the stationary equations for $\beta$. A rational interval certificate verifies the required determinants. The result is independent of whether $\beta$ is globally optimal.
\end{abstract}

\section{A constant from bilateral trade}
In two-unit bilateral trade a seller and a buyer face the same posted price for both units. How much of the efficient expected welfare can the best such price guarantee? Lin et al.~\cite[Proposition 13.2]{Lin} obtained a sharp answer for a family described by a concave curve. They conjectured that its minimum ratio
\[
 \beta=r_{\rm fam}=0.729080362598817711\ldots
\]
is also the unrestricted two-unit value \cite[Conjecture 13.3]{Lin}. Pei \cite[Theorem 1]{Pei} established a local stability estimate near their candidate worst buyer. Here we study a different question about the same constant. Can one recover it by solving a succession of one-variable equations?

Our answer uses the complex Schanuel statement (SC). For any $n$ rationally independent complex numbers, the field generated by them and their exponentials has transcendence degree at least $n$ over $\mathbb Q$. We take SC as a hypothesis throughout the arithmetic argument. For the December 2026 manuscript asserting SC, see OpenAI \cite{OpenAI}.

\subsection*{Allowed operations}
Start at $\overline{\mathbb Q}$. At a step over an algebraically closed subfield $E$ of $\mathbb C$ choose slopes $c_1,\ldots,c_m\in E$ linearly independent over $\mathbb Q$, with $m\ge1$, and a nonzero polynomial $P\in E[X,Y_1,\ldots,Y_m]$. Choose any complex solution of
\[
 P(w,e^{c_1w},\ldots,e^{c_mw})=0.
\]
Adjoin $w$ and the displayed exponentials to $E$ and take algebraic closure in $\mathbb C$. Let $\mathcal T$ be the union over all finite towers of such steps. It is an algebraically closed field since any finite list of constructions can be concatenated. Rational independence prevents vacuous equations. Indeed distinct exponential monomials have distinct exponents, and exponentials with distinct exponents are independent over $\mathbb C[X]$. To see this, isolate a term with exponent $\lambda$ by applying, for each other exponent $\mu$, a power of $\frac{d}{dX}-\mu$ larger than the degree of its polynomial coefficient. These operators kill the other terms and are injective on $e^{\lambda X}\mathbb C[X]$.

With slope one the equations $X-a=0$, $Y_1-a=0$ and $XY_1-a=0$ give exponentials, logarithms and Lambert $W$ values, respectively. Every branch giving a finite value is allowed. The field also contains $\pi$ and the values obtained by applying trigonometric functions and their inverses where defined.

\begin{theorem}\label{main}
Assume SC. The family minimum $\beta$ is transcendental over $\mathcal T$. More precisely, any two of the eight quantities $t,p,\beta,C,I,kI,U,W$ of Section~\ref{coordinates} are algebraically independent over $\mathcal T$.
\end{theorem}

\subsection*{Relation to earlier work}
The single-exponential theorem of F.-C. Lin, as stated in Chow \cite[Theorem 1]{Chow}, excludes elementary solutions of certain irreducible polynomial relations between a number and its exponential under SC. Wang \cite[Theorems 1 and 2]{Wang} treats several algebraic slopes and proves algebraic independence results for Lambert values over elementary numbers. We allow solutions of such equations as intermediate operations. Both the coefficients and the slopes can depend on the preceding solutions.

The key point is that the stationary equations yield two arguments $z_1,z_2$ whose values and exponentials together have transcendence degree two. We show that every nonzero integral combination $z$ of the two arguments still contributes two degrees through $(z,e^z)$. This property obstructs the first step of a tower that could create a rational linear relation with the arguments. It does not preclude a coupled implicit description, which is precisely how the family constant arises.

\section{A criterion for successive equations}
\begin{lemma}\label{tower}
Suppose SC holds. Let $K$ be an algebraically closed subfield of $\mathbb C$ of transcendence degree two over $\mathbb Q$, containing $z_1,z_2$ and their exponentials. Suppose $z_1,z_2$ are algebraically independent and every nonzero integral combination $z$ has $z,e^z$ algebraically independent over $\mathbb Q$. Then $\operatorname{trdeg}_{\mathcal T} K\mathcal T=2$.
\end{lemma}
\begin{proof}
Keep the rational span $V$ of all arguments $c_jw$ adjoined so far, of dimension $n$, and let $E$ be the current field. Its elements include $V$ and all their exponentials, by algebraic closure. Each step increases transcendence degree by at most the increase in $n$. If the new arguments are independent modulo $V$, the polynomial saves one degree. If a nontrivial combination is in $V$, then $w\in E$ and only the exponentials of a basis modulo $V$ are needed up to algebraic closure. SC gives the reverse inequality. Thus $\operatorname{trdeg}_{\mathbb Q}E=n$.

Inductively assume $\operatorname{trdeg}_E KE=2$, true initially. Every algebraically independent pair in $K$ remains independent over $E$, since the rest of $K$ is algebraic over that pair. In particular $V$ meets $Z=\mathbb Qz_1+\mathbb Qz_2$ only at zero. We show this still holds after adjoining the new argument space $D=\sum_j\mathbb Q c_jw$. If $w\in E$ it is immediate. Otherwise $D$ has dimension $m$ modulo $V$. The intersection $(D+V)\cap Z$ has dimension at most one, since it is contained in $E+Ew$ and two independent rational combinations of the $z_i$ would generate transcendence degree two over $E$.

If the dimension is one, clear denominators to obtain $cw=z+v$ with $0\ne c\in E$, $0\ne z\in Z$ an integral combination, and $v\in V$. Since $w=(z+v)/c$ and $e^{cw}=e^ze^v$ with $e^v\in E^\times$, the pair $w,e^{cw}$ belongs to $KE$ and is algebraically independent over $E$. Complete $cw$ to a basis of $D$ with $m-1$ further arguments. Their span meets $V+Z$ trivially, since the only line in $D$ lying in $V+Z$ is $\mathbb Qcw$. Together with a basis of $V$ and $z_1,z_2$, those further arguments are rationally independent. All arguments belong to $KE$. SC forces the $m-1$ further exponentials to be algebraically independent over $KE$, already of transcendence degree $n+2$ over $\mathbb Q$. Thus $w$ and all $m$ exponentials have transcendence degree $m+1$ over $E$ (changing rational bases preserves algebraic closures). This contradicts the polynomial relation. Hence the intersection is zero. Writing $E'$ for the new field and $n'=\dim_{\mathbb Q}(V+D)$, SC on the enlarged basis and $z_1,z_2$ gives $\operatorname{trdeg}_{\mathbb Q}KE'\ge n'+2$. Since $\operatorname{trdeg}_{\mathbb Q}E'=n'$, the induction follows. Every algebraic relation uses finitely many coefficients, giving the result over the union.
\end{proof}

\section{Algebraic coordinates}\label{coordinates}
We give all formulas needed to specify the constant. We use the family parameters of \cite[(63)--(65), (97)--(101)]{Lin}, suppressing the family subscript. The scalar $p$ is a curve parameter. The notation $L,R$ denotes the two contact heights, and $q,r$ the corresponding dimensionless slopes. All real square roots below are positive. Write $d=1/\beta-1$, $\delta=(p+t)/2$, $e=(1+t)/2$, $v=1-e$, and define
\begin{align*}
 L&=p\sqrt{(\delta+d)/(t+d)}, &q&=1-\delta/L, &C&=(\delta+d)q/L,\\
 r&=\frac{2vC}{v+\sqrt{v^2+4C(C-v^2)}}, &D(s)&=s^2-s+C, &h&=\frac{dr(1-r)}{eD(r)},\\
 R&=e/(1-r), &\xi_l&=L-\delta, &\xi_r&=rR/h .
\end{align*}
The stationary algebraic relation is
\[
 A=d/t^2-2d-1/p-(t+d)/p^2+v(v-r)/(e(v+r))=0 .
\]
Set $a=(1/t-1/p)/2$, $N=2/(1+t)$, $m=Nt$ and
\begin{align*}
 M&=N\left(a+1/p-1/L+(q-r)/d+(1/R-1)/h-v/h\right),\\
 I&=\frac{2(1+d)+dM-3+m-ma}{NC},\qquad U=\xi_r/\xi_l,\\
 k&=\sqrt{C-1/4},\qquad x=(q-1/2)/k,\quad y=(r-1/2)/k,\quad W=(x-y)/(1+xy).
\end{align*}
Here $M$ denotes initial seller welfare and $W$ is an auxiliary phase coordinate unrelated to the Lambert function. These definitions use only algebraic operations. The value equation and contact matching in \cite{Lin} yield
\[
 I=\log U=\int_r^q\frac{ds}{D(s)},\qquad kI=\arctan x-\arctan y .
\]
Indeed (97) gives efficient gains $3-m+ma+NC\log U$, and the stationary phase integral gives the same logarithm. Completing the square gives $D(s)=(s-1/2)^2+k^2$. Conversely the two real equations $I=\log U$ and $kI=\arctan x-\arctan y$ give the phase and value conditions. To check the phase equation (100) of \cite{Lin}, use $D(q)=d\xi_l/L^2$ and $D(r)=d\xi_r/R^2$ to reduce its left side to $(I-\log U)/2$. In particular
\[
 z_1=I,\quad z_2=2ikI,\qquad e^{z_1}=U,\quad
 e^{z_2}=(1+iW)/(1-iW).
\]

\section{Algebraic rank}
Write $[f,g]=\det\partial(A,f,g)/\partial(t,p,d)$, differentiating only the algebraic formulas. The certificate below shows that $[f,g]\ne0$ for every distinct pair in the theorem and that
\[
 [I,U]<0,\qquad [kI,W]>0.
\]
Let $K$ be the algebraic closure of $\mathbb Q(t,p,d)$ in $\mathbb C$. All the algebraic coordinates and both graph pairs lie in $K$. The space of field differentials over $\overline{\mathbb Q}$ is spanned by the differentials of $t,p,d$, with the nonzero coefficient relation from $A=0$. Algebraic square roots differentiate by their defining equations, all radicands being positive here. Thus the transcendence degree is at most two. SC gives at least two since $z_1$ is positive real and $z_2$ nonzero purely imaginary. In characteristic zero the dimension of the differential space equals transcendence degree, as seen by choosing a transcendence basis and extending derivations separably. Hence the displayed relation spans the kernel, and nonzero brackets give independent pairs. In particular $z_1,z_2$ are algebraically independent.

For integers $a',b'$ not both zero put $z=a'I+2ib'kI$. Differentiate the algebraic product for $e^z$, without using a chain rule for the complex exponential on field differentials. In the space of field differentials we have
\[
 \frac{\mathrm d(e^z)}{e^z}=a'\frac{\mathrm dU}{U}
                    +2ib'\frac{\mathrm dW}{1+W^2},
\]
since $e^z=U^{a'}((1+iW)/(1-iW))^{b'}$. All the algebraic coordinates at the stationary point are real. Taking the real part of the resulting bracket gives
\[
 \operatorname{Re}\frac{[z,e^z]}{e^z}
 = (a')^2\frac{[I,U]}{U}-4(b')^2\frac{[kI,W]}{1+W^2}<0.
\]
Both summands are nonpositive and at least one is strictly negative. Thus $z,e^z$ are algebraically independent. Lemma~\ref{tower} proves Theorem~\ref{main}.

\section{Rational verification}
The accompanying \texttt{anc/certify.py} uses integer endpoints scaled by $10^{60}$ and forward interval derivatives. Center a cube of radius $10^{-19}$ at
\begin{align*}
 t_0&=0.31782752013125437578018,\\
 p_0&=0.671601354875950253056169,\\
 d_0&=0.371590912743123738011038 .
\end{align*}
For $F=(A,I-\log U,kI-\arctan x+\arctan y)$ let $B$ be the exact inverse of the rational midpoint of the interval Jacobian at the center. The program encloses $B$ outward, checks $\|BF_0\|_\infty<10^{-22}$ and $\|\mathrm{Id}-BF'\|_\infty<10^{-3}$ throughout the cube. Thus $u\mapsto u-BF(u)$ contracts the cube into itself and has a zero of $F$ as its unique fixed point. The code checks the physical contact order, the trial interval and $C>1/4$ there. With $0<r<q<1$ the phase integral has no pole; the phase and length equations are exactly the physical reconstruction in \cite[Lemma D.6 and proof of Proposition 13.2]{Lin}. Their self-consistency uniqueness identifies the enclosed root with the family optimum. The resulting bound is
\[
 0.7290803625988177118<\beta<0.7290803625988177120.
\]
The analytic evaluations use $2\operatorname{atanh}((U-1)/(U+1))$ for $\log U$ and the arctangent series. Each monotone series is evaluated at both endpoints using 180 odd powers. The squared argument is below $1/2$, so the absolute tail before outer multiplication is at most $2^{-179}$. Square roots use integer square roots. Finally all 28 algebraic brackets are enclosed on the whole cube. The certificate asserts that every interval excludes zero and checks the two signs used in the proof separately. The analytic equations are used for root location only.
\paragraph{Reproduction and methodology.}
Run \texttt{python3 anc/certify.py} with assertions enabled (Python 3.9 or later, standard library only). The optional \texttt{anc/crosscheck.py} uses \texttt{mpmath} to check the signs numerically by solving for $p$ and taking finite differences in $(t,\beta)$. Only the interval calculation enters the proof. The author directed the investigation. OpenAI ChatGPT and Codex developed the arguments, wrote the text and code, searched the literature and assisted with verification. These checks do not constitute formal verification.

\end{document}